\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,microtype}
\usepackage{enumitem}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\usepackage[hidelinks]{hyperref}
\hypersetup{linkbordercolor={0 0 0},citebordercolor={0 0 0},urlbordercolor={0 0 0}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\hspace{.15em}#1}}
\hypersetup{pdftitle={A four-corner law for random rigidity of Miura sheets},pdfauthor={Zijun Meng},pdfkeywords={Miura-ori, rigidity percolation, random processes, adaptive selection}}
\title[Random rigidity of Miura sheets]{A four-corner law for random rigidity of Miura sheets}
\author{Zijun Meng}
\date{2 January 2027}

\begin{document}
\begin{abstract}
How many random facet constraints reduce a folded Miura sheet to its single internal folding mode? We prove that at every fixed positive pin density under independent sampling the residual infinitesimal motions, modulo the fully constrained motions, localize near the four corners. Four independent quarter-plane problems determine the limiting law. With a fixed number $k$ of candidates per step, choosing a rank gain whenever possible and breaking ties uniformly is asymptotically optimal. The completion fraction has a nondegenerate limit, with one-choice median between $0.86011623$ and $0.86011630$. When $k$ grows proportionally to the side length, a different tie-breaking rule replaces a sum of two time costs by their maximum. For $k$ growing faster than the side length it achieves the exact rank minimum with high probability. The laws concern exact rank and depend on the fold geometry through a countable dense set of exceptional parameters.
\end{abstract}
\maketitle

\section{Introduction}

A folded sheet with flexible quadrilateral facets has many more infinitesimal motions than a sheet whose facets must remain planar. Constraining a single facet can remove at most one degree of freedom. One can therefore measure the efficiency of a sequence of constraints by counting the steps that remove none. The final few degrees of freedom pose a particular difficulty. A deformation confined to one corner can survive even after almost the entire sheet has been constrained.

Chen and Mahadevan~\cite{cm} studied this problem for the Miura pattern and identified the rank count and the role of the boundary. Li and Choi~\cite{lc} introduced a choice between randomly sampled facets. Their simulations address how the transition to one internal degree of freedom depends on the number of choices. Their subsequent analysis of general origami structures~\cite{general} gives bounds on individual rank changes and raises the question of the distribution of the transition density. Here we determine this distribution for the regular square Miura sheet and compare adaptive selection policies.

The key point is that the entire space of surviving motions can be recovered from four small triangles at any fixed positive density of independent constraints. Checking the four individual corner facets alone can miss a deformation occupying several layers of a triangle. We derive a scalar compatibility equation, bound the time needed to eliminate all modes visible outside the triangles, and use the remaining corner systems to describe the transition. This also identifies which rank gains to prioritize when many choices are available.

\subsection{Geometry and sampling}

Start with an $L\times L$ array of quadrilateral facets, $L\ge 2$, with vertices indexed from $0$ to $L$ along each axis. In a fixed folded configuration, the edge from $(i,j)$ to $(i,j+1)$ has vector $A_j$, and the edge to $(i+1,j)$ has vector $B_i$, where
\[
 A_j=(a,b(-1)^j,0),\qquad B_i=(0,c,d(-1)^i),\qquad abcd\ne0 .
\]
Edge lengths and one diagonal length per facet are fixed to first order. A pin adds first-order planarity on that facet. All motions here are infinitesimal at this configuration. Completion means that the pins have the same effect as pinning every facet. At completion a single internal degree of freedom remains after removing rigid motions.

The model specializes to the square sheets studied by Chen and Mahadevan~\cite{cm} and Li and Choi~\cite{lc}. The latter's published \href{https://github.com/garyptchoi/origami-explosive-percolation/blob/main/generate_miura_ori.m}{coordinate generator} gives, up to translation,
\[
 (a,b,c,d)=(2\cos\gamma,-2\sin\gamma,2,-2\sin\theta).
\]
Their \href{https://github.com/garyptchoi/origami-explosive-percolation/blob/main/run_simulation_sqaure.m}{simulation} uses numerical rank. We study its exact-rank idealization. Work with $N=L^2$ facets, required rank $r=4L-4$, and parameters
\[
 \lambda=b/c,\qquad t=\lambda^{-2}>0,\qquad z=t/(1+t)\in(0,1).
\]
Here $t=1/\sin^2\gamma$ in the generator, which realizes every $t>1$ and has default $t=2$. The edge model above also covers $0<t\le1$.

Fix an integer $1\le k\le N$. Conditional on the entire past, sample $k$ distinct remaining facets uniformly at each step, using all if fewer than $k$ remain. Choose one, remove only that facet from the pool, and pin it. The fast rule selects a rank-increasing facet if possible, with uniform ties. Write $T_k$ for its step of completion. A policy may use the entire observed history but cannot anticipate future draws.

\subsection{Main results}
All limits are taken as $L\to\infty$ at fixed geometry. An event holds with high probability if its probability tends to one. The variable $q$ in the corner tests below denotes the probability that a site remains unpinned.

\begin{theorem}[Completion law]\label{th:law}
There is a continuous strictly decreasing function $F_z:[0,1]\to[0,1]$, specified by finite linear systems in Section~\ref{sec:corner}, with $F_z(0)=1$ and $F_z(1)=0$. Let $S_z$ have distribution $\Prob(S_z\le x)=F_z(e^{-x})^4$ for $x\ge0$.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item For each fixed $k$ and $0<\rho<1$,
\[
 \lim_{L\to\infty}\Prob(T_k\le\lfloor\rho N\rfloor)
   = F_z\big((1-\rho)^k\big)^4 .
\]
No sequence of adaptive policies with the same sampling rule can exceed this limit in limsup.
\item If $k\to\infty$ and $k=o(N)$, then
\[
 \frac{k}{N}(T_k-r)\ \Longrightarrow\ S_z.
\]
In particular, if $k/L\to\alpha\in(0,\infty)$, then $T_k/L\Rightarrow4+S_z/\alpha$. For $k/L\to\infty$, $k=o(N)$, $T_k/r\to1$ in probability, yet the probability of hitting $r$ exactly tends to zero.
\end{enumerate}
\end{theorem}

\begin{theorem}[Priority for corner modes]\label{th:optimal}
There is a single rule, specified in Section~\ref{sec:priority}, which always takes a rank gain when available. Write $T^{\rm c}_k$ for its completion time.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item For fixed $k$ this rule attains the limit in Theorem~\ref{th:law}(i).
\item If $k\to\infty$ and $k/L\to\alpha\in[0,\infty)$, then
\[
  \frac{k T^{\rm c}_k}{N}\ \Longrightarrow\ \max\{4\alpha,S_z\}.
\]
For any sequence of policies with times $T^\pi_k$ and every $y>0$,
\[
 \limsup_{L\to\infty}\Prob(kT^\pi_k/N\le y)
 \ \le\ \Prob(\max\{4\alpha,S_z\}\le y).
\]
The matching convergence of distribution functions is asserted at continuity points.
\item If $k/L\to\infty$, then $\Prob(T^{\rm c}_k=r)\to1$. This growth condition is necessary for any policy to complete at $r$ with probability tending to one.
\end{enumerate}
\end{theorem}

For example, with $k=L$ the two limits for the number of steps divided by $L$ are $4+S_z$ and $\max\{4,S_z\}$. The second rule can use the period in which most rank gains occur to pin the corners as well. The atom at $4$ concerns completion close to the rank minimum on the scale $L$. It does not determine the probability of completing at exactly $4L-4$.

\begin{theorem}[Exceptional parameters]\label{th:exceptions}
For each $0<q<1$, $F_z(q)$ takes a common generic value outside a countable dense set of algebraic $z$ in $(0,1)$. At every point of this same set the value is strictly smaller, and the punctured limit equals the generic value. In particular $t=(1+\sqrt5)/2$ is exceptional.
\end{theorem}

\subsection{Relation to earlier work}

Li and Choi~\cite[Eq.~(3.5)]{lc} fit the median excess over $r/N$ by $(1+7.8k/L)^{-1.4}$ using sheets of side $5,10,\ldots,30$. Extrapolating this expression to large $L$ at fixed $k$ gives one. Theorem~\ref{th:law} gives $1-q_*^{1/k}$, where $F_z(q_*)^4=1/2$. For one choice we also certify exact finite medians for six side lengths in Section~\ref{sec:finite}. This comparison distinguishes a finite-size fit from a limiting distribution. The numerical rank tolerance used in a simulation can matter at exceptional geometries.

McInerney, Paulino and Rocklin~\cite{mcinerney} formulate local compatibility for parallelogram origami in terms of vertex folding and face bending. Our calculation uses one scalar per facet and keeps the free boundary. The resulting coordinate constraints allow a direct comparison with the choice process for monotone Boolean functions studied by Fraiman, Lichev and Mitsche~\cite{boolean}. Their calculation of probabilities that sites are never offered provides a general obstruction. Here localization makes that obstruction sharp in the limits above. We use the three-corner propagation rule of Frob\"ose bootstrap percolation~\cite{bootstrap} as a sufficient condition for a coordinate to vanish. The full linear equations retain information beyond this rule, including the dependence on $z$.

\section{Eliminating vertex velocities}

\begin{lemma}\label{lem:cross}
The space of admissible infinitesimal motions modulo motions with all facets planar is isomorphic to the arrays $u=(u_{ij})_{0\le i,j<L}$ satisfying
\begin{equation}\label{eq:cross}
 u_{i,j+1}-u_{i,j-1}
   =\lambda(-1)^{j-1}(u_{i+1,j}-u_{i-1,j}),
       \qquad 1\le i,j\le L-2 .
\end{equation}
A pin on facet $(i,j)$ sets $u_{ij}=0$. The dimension before imposing any pins is $4L-4$ in this quotient.
\end{lemma}

\begin{proof}
For vertex velocities $v_{ij}$ write $X_{ij}=\Delta_j v_{ij}$ and $Y_{ij}=\Delta_i v_{ij}$ for the forward edge variations. Edge constraints give $A_j\cdot X_{ij}=B_i\cdot Y_{ij}=0$. The mixed difference is orthogonal to both edges, so
\[
 \Delta_i X_{ij}=\Delta_jY_{ij}=u_{ij}(A_j\times B_i).
\]
The derivative of the scalar triple product expressing planarity is $u_{ij}|A_j\times B_i|^2$, up to the choice of sign. Either diagonal constraint is equivalent to
$A_j\cdot Y_{ij}+B_i\cdot X_{ij}=0$.
Apply the two-step shift minus identity first in $i$ and then in $j$ to this last scalar equation. Writing $\sigma=(-1)^j$, $\tau=(-1)^i$, the coefficients are
\[
 A_j\cdot(A_{j+1}\times B_i)=-2ab d\,\sigma\tau,\qquad
 B_i\cdot(A_j\times B_{i+1})=2ac d\,\tau .
\]
Indeed, periodicity makes $A_j$ and $B_i$ invariant under both shifts. In $A_j\cdot(Y_{i,j+2}-Y_{ij})$ only the increment with $A_{j+1}$ survives, and in $B_i\cdot(X_{i+2,j}-X_{ij})$ only the increment with $B_{i+1}$ survives. The resulting identity is
\[
 -b\sigma (u_{i+2,j+1}-u_{i,j+1})
 +c(u_{i+1,j+2}-u_{i+1,j})=0 .
\]
Shifting the center to $(i+1,j+1)$ gives \eqref{eq:cross}.

To prove sufficiency, count dimensions without assuming independence of any bar constraints. The space of bar motions has dimension at least
$3(L+1)^2-2L(L+1)-L^2=4L+3$.
When $u=0$, $X_{ij}=x_j$ and $Y_{ij}=y_i$. The two numbers $B_0\cdot x_j,B_1\cdot x_j$ specify any $x_j\in A_j^\perp$ freely because $A_j,B_0,B_1$ span $\R^3$. Similarly $A_0\cdot y_i,A_1\cdot y_i$ specify $y_i\in B_i^\perp$. The diagonal equations identify these numbers with opposite signs, leaving four arbitrary entries indexed by the two parities. These variations integrate to velocities by summing along the grid, with three free translations. The kernel has dimension seven, including the six rigid motions, which are independent since the vertices contain a noncollinear triple. Thus the image has dimension at least $4L-4$. Equation~\eqref{eq:cross} determines the interior of each succeeding row from the preceding two, leaving just two full rows and two side entries on every later row. Its solution space has dimension at most $4L-4$, proving equality and surjectivity.
\end{proof}

\section{Finite and infinite corner tests}\label{sec:corner}

In the quadrant $i,j\ge0$ use \eqref{eq:cross} at all centers $i,j\ge1$. Reflecting indices about the opposite boundaries of a finite square changes at most the sign of $\lambda$. Multiplying by $(-1)^i$ reverses that sign without changing zeros. Thus all four corners have the same test.

Write $h=i+j$ and initially put $w_h(j)=m_j u_{h-j,j}$, with $m_0=1$, $m_j/m_{j-1}=\lambda(-1)^{j-1}$. Using the cross with center $(h-j-1,j)$ gives
\[
 w_{h-2}(j)-w_{h-2}(j-1)=w_h(j)+t w_h(j+1),\qquad 1\le j\le h-2.
\]
After multiplying each row by $(1+t)^{\lfloor h/2\rfloor}$ and using $f$ for the rescaled array, this becomes
\begin{equation}\label{eq:down}
 f_{h-2}(j)-f_{h-2}(j-1)=(1-z)f_h(j)+z f_h(j+1).
\end{equation}
Each row $h$ has entries $j=0,\ldots,h$. Pinning means the corresponding entry is zero. Given higher rows, each lower row has one free additive constant. For an array supported on $h<H$, set all rows $h\ge H$ to zero and enforce every equation, including those coming from the zero rows. This last convention is essential at the outer boundary.

Pin each site independently with probability $1-q$. Define $F_{z,H}(q)$ as the probability that the only such truncated solution is zero. Set $F_z(q)$ to be the probability that there is no nonzero finitely supported solution in the quadrant. Then $F_{z,H}\downarrow F_z$. An outermost nonzero row $h$ is constant in the rescaled coordinates and entirely unpinned. Hence
\begin{equation}\label{eq:tail}
 0\le F_{z,H}(q)-F_z(q)\le \sum_{h\ge H}q^{h+1}
   =q^{H+1}/(1-q),\qquad 0\le q<1 .
\end{equation}
The infinite-dimensional language entails no limit ambiguity. Almost surely for $q<1$ only finitely many rows are wholly unpinned. Thus the vector space of finite-support solutions has finite dimension. Moreover,
\[
 0<\prod_{j=1}^\infty(1-q^j)\ \le F_z(q)\le1-q\qquad(0<q<1).
\]
The product on the left is the probability of a pin on every row and is positive since $\sum_{j\ge1}q^j<\infty$. The singleton at the origin is unconstrained by the recurrence and independent of the rest. Consequently $F_z(q)=(1-q)G_z(q)$ with $G_z$ positive and nonincreasing on $[0,1)$. Strict decrease and continuity follow by monotonicity, \eqref{eq:tail} and the endpoint bounds.

\section{Localization at the four corners}\label{sec:localize}

Let $\mathcal V$ be the solution space of \eqref{eq:cross} before any pins. For $1\le H\le\lfloor L/8\rfloor$ let $C_H$ be the union of the four triangles $h<H$, with $h$ measured from the respective corner. Write $P_H$ for restriction to the sites outside $C_H$, and $K_H=\ker(P_H|_{\mathcal V})$. For large $L$ no cross can meet two of the triangles. A field supported there solves the finite equations precisely when its four zero extensions solve the respective quadrant equations. Indeed, every quadrant cross that touches a triangle lies within the sheet, and all remaining equations are zero. Thus $K_H$ is the direct sum of four truncated spaces and $\dim K_H=4H$, by the free row constants in \eqref{eq:down}. This identification remains valid after imposing any pins, with the dimension then given by the four pinned tests.

\begin{lemma}[Exterior coordinates]\label{lem:exterior}
For all sufficiently large $L$ and the above range of $H$, every $j$-dimensional subspace of $P_H\mathcal V$ is nonzero on at least $(H+1)j$ sites, in the sense that each such coordinate is nonzero on some member of the subspace.
\end{lemma}
\begin{proof}
Three vanishing arms of an interior cross force the fourth. Split the sites by the parity of $i+j$ and use coordinates
\[
 X=(i+j-L+1)/2,\qquad Y=(i-j)/2,\qquad R=(L-1)/2.
\]
Each parity gives a translate of the unit lattice in the diamond $|X|+|Y|\le R$. The four arms form a unit square, and conversely every unit lattice square in the diamond has an interior cross center.

We construct a random set of exterior coordinates whose values determine the whole exterior (Figure~\ref{fig:diamond}). It suffices to prove that zeros on this set force all exterior entries to vanish. Within the central square $|X|,|Y|\le R/2$ each parity lattice is a rectangle. On each rectangle choose one entire row and one entire column independently and uniformly. They force the rectangle to vanish by successively filling unit squares in the four quadrants about their intersection.

Outside the central square there are four triangular regions. In $X<-R/2$ the lines of constant $X$ are the layers $h=i+j<R$. Proceed toward the origin on each parity, decreasing $h$ by two, stopping after the last layer with $h\ge H$. For each such layer select one site uniformly. Adjacent sites on the layer form a square with two sites on the preceding line toward the center. On the first step those two sites lie in the central square, since their $Y$ coordinates agree with those on the new layer. One zero on the new layer therefore forces the entire layer to vanish. Reflection handles the other three regions.

Every exterior site has selection probability at most $1/(H+1)$. Indeed each outer layer has at least $H+1$ sites, and on a central rectangle with side counts $a',b'\ge (L-1)/2-1$ the probability is at most $1/a'+1/b'\le 1/(H+1)$ for large $L$. Restriction to the chosen set is injective on the subspace, so it always contains at least $j$ coordinates nonzero on that subspace. Taking expectations proves the assertion.
\end{proof}

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{4.3pt}
\begin{picture}(82,35)(-2,-1)
\multiput(14,2)(1,0){5}{\circle*{0.30}}
\multiput(13,3)(1,0){7}{\circle*{0.30}}
\multiput(12,4)(1,0){9}{\circle*{0.30}}
\multiput(11,5)(1,0){11}{\circle*{0.30}}
\multiput(10,6)(1,0){13}{\circle*{0.30}}
\multiput(9,7)(1,0){15}{\circle*{0.30}}
\multiput(8,8)(1,0){17}{\circle*{0.30}}
\multiput(7,9)(1,0){19}{\circle*{0.30}}
\multiput(6,10)(1,0){21}{\circle*{0.30}}
\multiput(5,11)(1,0){23}{\circle*{0.30}}
\multiput(4,12)(1,0){25}{\circle*{0.30}}
\multiput(3,13)(1,0){27}{\circle*{0.30}}
\multiput(2,14)(1,0){29}{\circle*{0.30}}
\multiput(2,15)(1,0){29}{\circle*{0.30}}
\multiput(2,16)(1,0){29}{\circle*{0.30}}
\multiput(2,17)(1,0){29}{\circle*{0.30}}
\multiput(2,18)(1,0){29}{\circle*{0.30}}
\multiput(3,19)(1,0){27}{\circle*{0.30}}
\multiput(4,20)(1,0){25}{\circle*{0.30}}
\multiput(5,21)(1,0){23}{\circle*{0.30}}
\multiput(6,22)(1,0){21}{\circle*{0.30}}
\multiput(7,23)(1,0){19}{\circle*{0.30}}
\multiput(8,24)(1,0){17}{\circle*{0.30}}
\multiput(9,25)(1,0){15}{\circle*{0.30}}
\multiput(10,26)(1,0){13}{\circle*{0.30}}
\multiput(11,27)(1,0){11}{\circle*{0.30}}
\multiput(12,28)(1,0){9}{\circle*{0.30}}
\multiput(13,29)(1,0){7}{\circle*{0.30}}
\multiput(14,30)(1,0){5}{\circle*{0.30}}
{\linethickness{0.4pt}\put(8,8){\framebox(16,16){}}}%
\multiput(2,16)(1,0){29}{\circle*{0.93}}
\multiput(16,2)(0,1){29}{\circle*{0.93}}
\multiput(0,16)(32,0){2}{\circle{0.84}}
\multiput(16,0)(0,32){2}{\circle{0.84}}
\multiput(1,15)(0,1){3}{\circle{0.84}}
\multiput(31,15)(0,1){3}{\circle{0.84}}
\multiput(15,1)(1,0){3}{\circle{0.84}}
\multiput(15,31)(1,0){3}{\circle{0.84}}
\put(40,27){\makebox(36,2){\small\bfseries Propagation on one lattice}}
\put(45,14){\framebox(8,8){}}
\put(65,14){\framebox(8,8){}}
\put(56,18){\vector(1,0){6}}
\multiput(45,14)(8,0){2}{\circle*{1.55}}
\put(45,22){\circle*{1.55}}
\multiput(65,14)(8,0){2}{\circle*{1.55}}
\multiput(65,22)(8,0){2}{\circle*{1.55}}
\put(41,8){\circle*{1.1}}
\put(53,22){\makebox(0,0)[bl]{\small\ $?$}}
\put(41,4){\circle{0.84}}
\put(44,8){\makebox(0,0)[l]{\small Chosen coordinates}}
\put(44,4){\makebox(0,0)[l]{\small Sites in the four corners}}
\end{picture}
\caption{One determining set for the even lattice at $L=33$, $H=4$. The large filled dots select a row and a column in the central square, then one site per exterior layer down to $h=4$. Zeros on the selected sites propagate by the unit-square rule on the right. The open circles remain outside the test.}\label{fig:diamond}
\end{figure}

Give every facet an independent rate-one exponential clock, and pin it when the clock rings. Write $D_L(x)$ for the remaining dimension at time $x$, and $S_L$ for the completion time. At fixed $x>0$ the pins are independent with probability $1-e^{-x}$. On four independent quadrants use the same construction and write $D(x)$ for the sum of the four dimensions of finitely supported solutions.

\begin{lemma}\label{lem:bulk}
The finite-dimensional distributions of $D_L$ at strictly positive times converge to those of $D$. In particular $D_L(x)$ is tight for each $x>0$ and $S_L\Rightarrow S_z$.
\end{lemma}
\begin{proof}
Temporarily ignore all clocks in $C_H$. The possible exterior fields then form the subspace of $P_H\mathcal V$ vanishing at the exterior pins. At dimension $j>0$, at least $(H+1)j$ exterior clocks can reduce this dimension, by Lemma~\ref{lem:exterior}. They have not rung, and the other rings do not change this space. By memorylessness the expected time to eliminate the exterior is at most
\[
 \frac{1}{H+1}\sum_{j=1}^{r}\frac1j.
\]
Restoring the corner clocks can only help. Take $H=\lceil(\log L)^2\rceil$. By Markov's inequality the exterior vanishes with probability tending to one by any fixed $x>0$ and stays zero thereafter.

Couple the four triangles with the first $H$ layers of the four quadrants. The probability that any quadrant has a surviving finitely supported solution reaching layer $H$ or beyond at time $x$ is at most $4e^{-x(H+1)}/(1-e^{-x})$ by the outermost-row argument. On the complement of these two failure events, the finite and infinite dimensions agree at $x$ and at every later time, by the direct sum description. Apply this with $x$ the earliest time in a finite list. Completion by time $x$ is the event of zero dimension, which has limiting probability $F_z(e^{-x})^4$.
\end{proof}

\section{Coupling the choices to clock time}

Call an unpinned facet useful if its coordinate is nonzero on at least one surviving field. Pinning it raises rank by one. A useless facet remains useless. When $j$ gains are still needed, the set of useful facets has size $h_j\ge j$. It does not change during unsuccessful steps. At the next success the selected useful facet is uniform in this set by symmetry. The same is true in the exponential clock process by memorylessness. In that process the minimum of the useful clocks is exponential with rate $h_j$, independently of its winning site. We can consequently share the sequence of rank-increasing facets between the clocks and all the fast rules with uniform ties. It determines the numbers $h_j$, independently of a sequence $E_j$ of independent unit exponentials. In this coupling,
\[
 S_L=\sum_{j=1}^r E_j/h_j.
\]

For the uniform-tie fast rule, suppose $M$ facets remain at the beginning of a stage with $h=h_j$ useful. While the stage lasts, a draw from $m$ remaining facets fails with probability
\[
 p_m=\binom{m-h}{k}\big/\binom{m}{k}
\]
if $m\ge k$, and zero otherwise. Interpret impossible binomials in the numerator as zero. Generate the number $W_j$ of failures before success as the largest $w\ge0$ with
\[
 H_M(w)=\sum_{\ell=0}^{w-1} -\log p_{M-\ell}\ \le E_j ,
\]
using infinite hazard for a forced success. This inverse survival construction is exact. At a success, the conditional choice of useful facet is uniform independently of the waiting time. The remaining pool size decreases by $W_j+1$. Since $-\log p_m\ge kh/N$ by the product formula for sampling without replacement,
\begin{equation}\label{eq:dom}
 T_k=r+\sum_{j=1}^r W_j,\qquad 0\le (k/N)W_j\le E_j/h_j .
\end{equation}
Taking expectations gives $\E[(T_k-r)/N]\le k^{-1}\sum_{j=1}^r j^{-1}$.

\begin{proof}[Proof of Theorem~\ref{th:law}, fixed $k$]
Write $y=E_j/(kh)$. For $m\ge k+h$, expansion of $-\log p_m$ gives a sum of $k$ terms $-\log(1-h/(m-i))$, $0\le i<k$. Each is bounded below by $h/m$ and above by $h/(m-k-h+1)$. Comparing the resulting sums with integrals yields
\[
 (M-k-h)_+(1-e^{-y})\le W_j+1,\qquad
 W_j\le(M+1)(1-e^{-y}).
\]
For detail, the lower hazard sum at $w=W_j$ is at least $kh\log((M+1)/(M+1-w))$. For $w=W_j+1<M-k-h$, the upper sum is at most $kh\log((M-k-h)/(M-k-h-w))$. The remaining cases of the first inequality are immediate. Using $(k+h)(1-e^{-y})\le(k+h)y=E_j/h+E_j/k$, the remaining count after a stage differs from $M e^{-y}$ by at most $2+E_j/h+E_j/k$. Iteration, using contraction of the ideal maps, gives
\[
 |T_k-N(1-e^{-S_L/k})|\le 2r+S_L+k^{-1}\sum_{j=1}^r E_j .
\]
After division by $N$ the bound tends to zero in probability, since $r=O(L)$, $\E S_L\le\sum_{j=1}^r j^{-1}$ and $\E\sum_{j=1}^r E_j=r$. Lemma~\ref{lem:bulk} proves the claimed law, with convergence of quantiles at all levels in $(0,1)$ by continuity and strict increase of the limiting distribution on $[0,1]$. All positive moments converge since $0\le T_k/N\le1$.

For optimality we use the never-offered calculation of \cite[Lemma~3.1]{boolean}, extended to any fixed number of sites. Let any adaptive rule run for $u=\lfloor\rho N\rfloor$ draws, continuing after completion if necessary. Put $k_\ell=\min\{k,N-\ell\}$. For $s$ fixed specified sites, the probability none has been offered by this time is
\begin{equation}\label{eq:never}
 \prod_{\ell=0}^{u-1}\frac{\binom{N-\ell-s}{k_\ell}}{\binom{N-\ell}{k_\ell}}
 \ \longrightarrow\ (1-\rho)^{ks}.
\end{equation}
These sites necessarily remain in the pool before their first offer. A numerator is zero if fewer than $k_\ell$ other sites remain. For fixed $\rho<1$ and $k$, eventually $k_\ell=k$ throughout. The log of the product then equals $-ks\sum_{\ell<u}(N-\ell)^{-1}+O(1/N)$, giving the limit. Inclusion-exclusion gives independent limiting never-offered indicators on every fixed collection of sites. If a nonzero truncated corner field lives entirely on never-offered sites, no policy can have finished. The four tests give a limiting upper bound $F_{z,H}((1-\rho)^k)^4$ for every fixed $H$. Send $H$ to infinity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:law}, growing $k$]
By \eqref{eq:dom}, $T_k/N\le r/N+S_L/k=o_{\Prob}(1)$. The contribution of stages with $j>J$ to either the scaled failure count or the exponential clock time is at most $\sum_{j>J}E_j/h_j$. For any $x>0$ the probability this sum exceeds $x$ equals $\Prob(D_L(x)>J)$, uniformly small in the limit for large $J$ by Lemma~\ref{lem:bulk}.

For each of the last $J$ stages first restrict to $h_j\le B$, $E_j\le B$ with $B$ fixed. Throughout those stages, including the successful draw, $m/N\to1$ uniformly in probability. Since $k=o(N)$ the one-draw hazard is $(kh_j/N)(1+o_{\Prob}(1))$ uniformly there. The inequalities $H_M(W_j)\le E_j<H_M(W_j+1)$ and $k/N\to0$ imply $(k/N)W_j-E_j/h_j\to0$ in probability on the restriction. On $h_j>B$ the absolute difference is at most $E_j/B$, and the exponential tails handle $E_j>B$. Let $B$ and then $J$ increase. Thus $(k/N)(T_k-r)-S_L\to0$ in probability. The limit has no atom at zero, which also gives the assertion about exact completion.
\end{proof}

\section{How to break ties between rank gains}\label{sec:priority}

The rule in Theorem~\ref{th:optimal} uses the geometry of the remaining modes. Write $V\subseteq\mathcal V$ for the surviving space just before a draw. Among offered sites, first seek one whose coordinate is nonzero on $V\cap K_h$ for some $1\le h\le\lfloor L/8\rfloor$. Choose one with the smallest possible $h$. If none exists, take any useful site if possible and any site otherwise. Residual ties may be broken arbitrarily. The rule uses only the rank tests on the current sheet and its corners.

\subsection{Two kinds of rank gain}

Fix a height $H$ in the allowed range for the analysis. Track
\[
 c=\dim(V\cap K_H),\qquad j=\dim P_H V,\qquad c+j=\dim V.
\]
Initially $(c,j)=(4H,r-4H)$. A pin nonzero on $V\cap K_H$ decreases $c$ by one and leaves $j$ unchanged. Every other useful pin decreases $j$ by one and leaves $c$ unchanged. Call the former a corner gain at height $H$. Nestedness of the $K_h$ means the rule always takes such a gain if offered, simultaneously for each $H$.

Given the past, condition on no corner gain being offered whenever that event has positive probability. The candidates are uniform among the remaining sites excluding those that could give a corner gain. All useful exterior sites are still eligible. By Lemma~\ref{lem:exterior} there are at least $(H+1)j$ of them. Consequently at a draw without a corner gain and with $j>0$, the conditional probability of making no gain is at most
\[
 b_j=\exp\{-k(H+1)j/N\}.
\]
If all remaining sites are offered the bound holds as well. Let $B$ be the step at which $j$ first reaches zero and $W$ the number of wasted steps up to $B$. At fixed $j$, omit draws giving corner gains. The chance of at least $m$ successive failures in the remaining draws is at most $b_j^m$ by iterated conditioning. This is legitimate since at most $4H$ corner gains can occur and the bound applies conditionally at each next draw without one. Hence
\begin{equation}\label{eq:bulkcost}
 B\le r+W,\qquad
 \E W\le\sum_{j=1}^{r}\frac{b_j}{1-b_j}
 \le \frac{N}{k(H+1)}\sum_{j=1}^r\frac1j .
\end{equation}

\subsection{Completion on the scale of the number of offers}

Take $H=\lceil(\log L)^2\rceil$. Consider either fixed $k$ with $u=\lfloor\rho N\rfloor$, $0<\rho<1$, or $k\to\infty$ with $k=O(L)$ and $u=\lfloor yN/k\rfloor$, $y>0$. Continue drawing after completion when necessary. Let $A_u$ be the event that pinning \emph{all} sites ever offered by step $u$ kills $K_H$. For every policy, completion by $u$ requires $A_u$ and $u\ge r$. We claim
\begin{equation}\label{eq:offerlimit}
 \Prob(A_u)\longrightarrow F_z(q)^4,\qquad
 q=\begin{cases}(1-\rho)^k&\text{for fixed }k,\\
                  e^{-y}&\text{for growing }k.
 \end{cases}
\end{equation}
For any fixed number $s$ of specified sites, the product in \eqref{eq:never} gives joint nonappearance probability tending to $q^s$. In the growing case its logarithm is $-(1+o(1))uks/N$, since $u,k=o(N)$. Inclusion-exclusion proves the claim for any fixed height $H_0$ in place of $H$. A missed mode whose highest nonzero layer is $h\ge H_0$ requires a wholly unoffered row. At any row length $h+1$ the same product is bounded by $\exp(-uk(h+1)/N)$. Since $uk/N$ is bounded away from zero, the sum over four corners and $h\ge H_0$ tends uniformly to zero as $H_0$ increases. This proves \eqref{eq:offerlimit}.

At most $2H(H+1)$ sites lie in $C_H$. A union bound over pairs and draws shows that the probability of two or more such sites appearing together by step $u$ is
\[
 O\!\left(\frac{u k^2 H^4}{(N-u)^2}\right)=o(1)
\]
in both regimes. On the complementary event the rule has $c=0$ after $u$ draws exactly when $A_u$ holds. Indeed the unique corner offer, if present, is taken whenever its restriction to the surviving corner space is nonzero. Skipping a zero restriction leaves this space unchanged. Induction therefore gives the same surviving corner space as imposing all offers.

For fixed $k$, \eqref{eq:bulkcost} gives $B/N\to0$ in probability. For growing $k$ it gives $kB/N\le kr/N+o_{\Prob}(1)$, where $kr/N\to4\alpha$. Thus in the fixed case, and in the growing case for $y>4\alpha$, the probability of completion under the stated rule differs from $\Prob(A_u)$ by $o(1)$. For $y<4\alpha$ the rank bound precludes completion eventually. At equality the necessary event $A_u$ still gives the upper bound for all policies. This proves parts (i) and (ii) of Theorem~\ref{th:optimal}.

\subsection{Completing at the exact minimum}

Now take $H=\lfloor L/8\rfloor$. Whenever $c>0$ there are at least $c^2/8$ sites that yield corner gains. To see this, order the four families of layers by decreasing index $h$, breaking ties by corner. On the first layer at which a vector of $V\cap K_H$ can be nonzero, its rescaled row is constant by \eqref{eq:down}. Requiring this row to vanish cuts the dimension by one. Iterating inside the resulting subspace identifies $c$ distinct layers, every site of which is useful on the original corner space. There are at most four layers of each length, so the sum of their lengths is at least $\sum_{i=1}^c i/4\ge c^2/8$.

The expected number of draws without a corner gain before $c$ reaches zero is thus at most
\[
 \sum_{i=1}^{4H}\frac{1}{\exp(ki^2/(8N))-1}
 \le \frac{8N}{k}\sum_{i=1}^{\infty} i^{-2}.
\]
When $k/L\to\infty$ this is $o(L)$. Since $j$ starts at $r-4H$ and falls only on such draws, with high probability $c$ vanishes before $j$. For each $j>0$, any wasted step at this value requires the first draw without a corner gain at this value to be a failure. Otherwise $j$ decreases immediately at that draw and never returns. Thus the probability of any waste while $j>0$ is at most
\[
 \sum_{j\ge1} b_j=\frac{1}{\exp(k(H+1)/N)-1}=o(1).
\]
On the intersection of these high-probability events every step before completion gains rank. Conversely, if $k/L$ fails to diverge, pass to a subsequence on which $k/L\to\alpha<\infty$. The probability that a specified corner singleton is never offered in $r$ steps tends to $e^{-4\alpha}>0$ by the product formula. This rules out completion at the minimum with high probability, proving Theorem~\ref{th:optimal}(iii).

\section{Uniform ties with a positive fraction of all sites offered}

We return to the uniform tie-breaking rule and its time $T_k$. At this scale the integer waiting times matter. Use the four coupled quadrant processes of Lemma~\ref{lem:bulk} and define
\[
 s_j=\inf\{x>0:D(x)<j\},\qquad g_j=s_j-s_{j+1},\qquad j\ge1 .
\]
Almost surely, simultaneously at every positive rational time, the residual fields are supported on a finite random set by the outermost-row bound. Since the spaces decrease, this also holds at all positive times. From then on dimension can drop only by one at a time, at distinct clock times, and eventually vanishes. As $x\downarrow0$ the dimension diverges almost surely. Indeed initially every fixed triangle of height $H$ is unpinned for a positive time, giving $H$ freely specified row constants. Thus the $s_j$ are finite positive times, $s_j\downarrow0$ and $s_1$ has the law of $S_z$.

\begin{prop}\label{prop:linear}
If $k/N\to\theta\in(0,1)$ and $\ell=-\log(1-\theta)$, then
\[
 T_k-r\ \Longrightarrow\ \sum_{j\ge1}\lfloor g_j/\ell\rfloor .
\]
In particular the limiting probability of exact completion is $\Prob(\max_j g_j<\ell)\in(0,1)$. If $k/N\to1$ the probability tends to one.
\end{prop}
\begin{proof}
Write $s_{Lj}=\sum_{i\ge j}E_i/h_i$, with sums ending at $r$. Any fixed list of $s_{Lj}$ converges jointly to the corresponding $s_j$ by Lemma~\ref{lem:bulk}, using $\{s_{Lj}\le x\}=\{D_L(x)<j\}$. Each $s_j$ is one of countably many continuous clocks. The gaps have no atoms, since the clocks are pairwise independent with continuous densities and consecutive jumps are distinct. Thus $E_j/h_j$ converges jointly for fixed indices to $g_j$.

By \eqref{eq:dom}, $T_k/N\to0$ in probability. For bounded $h_j$, the failure probability when $m$ facets remain is also $\binom{m-k}{h_j}/\binom m{h_j}$, tending uniformly along the last fixed number of stages to $(1-\theta)^{h_j}$ in the sense that the difference tends to zero in probability. For each fixed $j$, \eqref{eq:dom} bounds $W_j$ by $NE_j/k=O_{\Prob}(1)$. Thus only a bounded number of hazards need be compared outside an event of arbitrarily small probability. The inverse survival construction gives $W_j=\lfloor(E_j/h_j)/\ell\rfloor$ with probability tending to one for those stages. More explicitly one can first bound $E_j,h_j$ and exclude a small neighborhood of the finitely many rounding boundaries. Large $h_j$ can be discarded since $\Prob(h_j>B)\le\Prob(E_j>\sqrt B)+\Prob(E_j/h_j\le B^{-1/2})$, whose limsup vanishes as $B$ increases.

Finally $\Prob(W_j\ge1)\le(1-k/N)^j$ by $h_j\ge j$ at the start of the stage. This controls the tail of the sum uniformly and gives the endpoint $\theta=1$. The limiting sum is finite since $\sum g_j=s_1$. Convergence of integer-valued variables implies convergence of the mass at zero. If $s_1<\ell$ the sum vanishes, an event of positive probability. Conversely a specified origin clock can exceed $2\ell$ while every other mode disappears by $\ell$, also with positive probability by independence of that singleton and the product bound of Section~\ref{sec:corner}. In this event the last gap exceeds $\ell$.
\end{proof}

\section{Geometry dependence in exact rank}\label{sec:shape}

\begin{proof}[Proof of Theorem~\ref{th:exceptions}]
Fix a finite triangle and a pin pattern. Equations~\eqref{eq:down} together with the pins form a matrix with entries in $\mathbb Z[z]$. Full column rank, if possible at all, can fail at only finitely many $z$ by the minors. Call a parameter exceptional if it makes at least one generically full-rank test fail. The union is countable and consists of algebraic numbers. Under the same pins every generic failure persists at every parameter. Conversely, for an exceptional test, realize its exact pin pattern and require at least one pin on every higher row. This has positive probability for every $0<q<1$ and excludes higher surviving modes. It witnesses a strict decrease from the generic $F$. At fixed $H$ all finite tests agree with the generic value off finitely many parameters. The uniform error bound~\eqref{eq:tail} gives the punctured limit at each point.

\emph{An explicit witness.}
Allow just the following 16 sites in the first eight layers to be unpinned, pinning all the others there.
\[
\begin{array}{c|ccc}
 h&7&5&3\\ \hline
 \text{free indices }j&0,\ldots,7&0,\ldots,5\ \text{except }2&1,2,3
\end{array}
\]
Every layer below 7 has a pin, so a nonzero solution has $f_7=1$ after rescaling. Descent gives
\[
 f_5(j)=j-2,\qquad f_3(j)=j(j+1)/2+(z-2)j .
\]
Both entries of $f_1$ must vanish, requiring
\[
 (1-z)f_3(1)+z f_3(2)=z^2+z-1=0 .
\]
This is also sufficient. It holds exactly at $t=(1+\sqrt5)/2$ among positive $t$. At the generator default $t=2$ the residual is $1/9$. Pinning all sites outside the indicated set gives the same comparison on every sheet with $L\ge9$. A quadrant cross meeting the set has center of layer at most eight, so each center coordinate is at most seven and all its arms lie on the sheet. The witness demonstrates a rank difference from $t=2$ on a given mask. The strict probability comparison at every density is with the generic law.

\emph{Density of exceptions.}
Choose odd $m\ge3$ and odd $D\ge m$. Set
\[
 \mu=(m+1)/2,\quad r_0=\mu+D,\quad s=(r_0+\mu+1)/2,\quad n=r_0+6 .
\]
Within layers $0,\ldots,n$, leave layer $n$ wholly free. On the three rows $n-2,n-4,n-6$ pin exactly $\{s\},\{r_0\},\{0,m\}$ respectively. On lower rows of the same parity pin just index zero, and pin all opposite-parity sites. All indices are integral and in range. Again a nonzero solution requires a nonzero top row. Normalize it to one. Then
\[
 f_{n-2}(j)=j-s,\qquad
 f_{n-4}(j)=\tfrac12(j-r_0)(j-\mu+2z).
\]
The two pins on $n-6$ require the sum of its first $m$ differences to vanish. All subsequent additive constants on that parity are freely set by their single pins. With $U$ uniform on $\{1,\ldots,m\}$ and $J$ an independent Bernoulli variable of mean $z$, the condition is
\begin{align*}
 0&=\E[(U+J-r_0)(U+J-\mu+2z)]\\
  &=2z^2+(1-3D)z+(m^2-1)/12 .
\end{align*}
This polynomial is nonconstant, so every interior root is exceptional. For any target $z_0\in(0,1)$ and large odd $m$, choose the odd $D$ nearest to $(m^2-1)/(36z_0)$. Eventually $D\ge m$. Dividing the polynomial by $3D$ gives uniform convergence on $[0,1]$ to $z_0-z$. Hence an interior root tends to the target.
\end{proof}

\paragraph{Scope of the exception.}
The interval $z>1/2$ alone already includes dense exceptions within the authors' generator. The full range $0<z<1$ is realizable with nonzero edge components in the stated model. For example, take $a=c=\sqrt z$ and $b=d=\sqrt{1-z}$, giving unit edges. The exceptional ranks impose exact equalities and need not be stable under perturbations or numerical rank tolerances. In particular, the empirical parameter insensitivity in \cite{lc} can coexist with Theorem~\ref{th:exceptions}.

\section{Quantiles with rigorous truncation error}\label{sec:median}

For the remainder let $p=1-q$. Row descent separates even and odd layers. If the highest nonzero layer is $h$, normalize it to one. The next layer is affine with slope one and the following layer is quadratic with leading coefficient $1/2$ wherever their lengths permit those degrees. This follows by taking successive finite differences in~\eqref{eq:down}. In particular these layers have at most one and two pins respectively.

\paragraph{A short certificate.}
Layer zero is independent. In the pair $(1,3)$, layer 1 needs a pin, and if layer 3 has none then layer 1 needs two. The pair $(2,4)$ follows the same rule. Thus
\begin{align}
 F_{z,5}(q)&=p(1-q^2-2pq^5)(1-q^3-3pq^7),\nonumber\\
 0\le F_{z,5}-F_z&\le q^9\left(\frac{q+4p}{1-q^2}+
                   \frac{p q^2}{(1-q^2)^2}\right).\label{eq:f5}
\end{align}
For the bound sum $q^{h+1}(q^{h-1}+(h-1)pq^{h-2})$ over $h\ge5$, by the first two necessary row conditions. Rational substitution brackets the unique root $F_z(q_*)^4=1/2$ by
\[
 \boxed{0.13988370<q_*<0.13988377}.
\]
For a limiting median density at most $\rho$, the smallest fixed $k$ satisfies $(1-\rho)^k\le q_*$. This yields $39$ choices at $5\%$ and $196$ at $1\%$, independent of the geometry. The statement takes $L$ to infinity first. At finite $L$ the lower bound $r/N$ alone can exceed the target.

\paragraph{Detecting a small difference.}
A sharper certificate follows from one additional layer of each parity. With $e_*=\mathbf1_{\{z=1/2\}}$,
\begin{align*}
 F_{z,7}(q)
 &=p\,(1-q^2-2pq^5-9p^2q^{10})\\[-2pt]
 &\qquad{}\cdot(1-q^3-3pq^7-18p^2q^{13}-e_*p^3q^{12}),\\
 0\le F_{z,7}-F_z &\le \frac{36q^{15}}{1-2q^3}\quad (2q^3<1).
\end{align*}
To verify the identity consider first a free top row $h=5$ or $6$ and require that the two lower rows alone previously passed. Write $(i,j)$ for the numbers of pins on rows $h-4,h-2$. A new failure requires $j\le1$, $1\le i\le2$ and $i=2$ if $j=0$. For $(2,0)$ the free intercept on the middle row and the free constant on the bottom row fit the two zeros uniquely. For $(1,1)$ each free constant fits one zero. These give respectively $1+8=9$ masks at $h=5$ and $3+15=18$ at $h=6$. For $(2,1)$, let the middle pin be at $s$ and the two bottom pins at $u<v$. Summing the differences requires $s=(u+v+1)/2+z$. The only possibility is $h=6$, $(u,v,s)=(0,2,2)$, $z=1/2$. This proves the formula. To bound the tail use the first three necessary row conditions. For $h\ge7$ a union bound over the possible one and two exempt sites gives $(h-1)\binom{h-3}{2}q^{3h-6}$. The successive ratio is at most $2q^3$.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Geometry & Lower bound on one-choice median & Upper bound\\
\midrule
$t\ne1$ & $0.860116251712$ & $0.860116251720$\\
$t=1$   & $0.860116251736$ & $0.860116251744$\\
\bottomrule
\end{tabular}
\end{center}
\noindent At the left endpoints $F_{z,7}(1-\rho)^4<1/2$. At the right endpoints the fourth power after subtracting the tail exceeds $1/2$. The $t=1$ row refers to the broader edge model, since the published generator would be degenerate at that value.

\section{Certified medians on finite sheets}\label{sec:finite}

For one choice, conditioning on the total number of pins gives a useful check at the sizes studied in~\cite{lc}. Write $G_L(m)=\Prob(T_1\le m)$ and $q=(N-m)/N$. The $m$ pinned sites form a uniform subset. For $L\ge19$ the four triangles of height seven are disjoint and no cross meets two of them. Indeed, a center touching such a triangle has distance at most seven from the corresponding corner in the grid metric.

Expand $F_{z,7}(q)^4=\sum_i a_i q^i$ with $p=1-q$ and set
\[
 U_L(m)=\sum_i a_i \frac{\binom{N-m}{i}}{\binom Ni}.
\]
This is the exact probability that all four truncated tests pass. To see why, expand the indicator of that event as a multilinear polynomial in the indicators of unpinned sites. Under independent sampling a monomial of degree $i$ has expectation $q^i$. Under uniform sampling with a fixed count, its expectation is the displayed binomial ratio. Grouping by degree gives the formula.

For the two central rectangles of Section~\ref{sec:localize}, write $a_\nu,w_\nu$ for the numbers of rows and columns on parity $\nu=0,1$. More explicitly, let $d_\nu$ count the integers in $[-R,R]$ of parity $\nu$. Since $2Y=i-j$ and $2X=i+j-L+1$, we have $a_\nu=d_\nu$ and $w_\nu=d_{(\nu-L+1)\bmod 2}$. Put
\[
 E(a,w)=\big(8q^2+(2q)^8\big)^{\lfloor a/2\rfloor}
             +a q^8+(w-8)q^a .
\]
\begin{prop}\label{prop:finite}
For $L\ge19$ and $1\le m\le N$,
\[
 U_L(m)-\frac{4q^8}{1-q}-\sum_{\nu=0}^1 E(a_\nu,w_\nu)
 \ \le\ G_L(m)\ \le\ U_L(m).
\]
\end{prop}
\begin{proof}
The upper bound follows by extending a surviving corner field by zero. For the lower bound, the chance that any $i$ specified sites are unpinned is at most $q^i$. In the first eight columns of a central rectangle pair adjacent rows disjointly. One pair fills its eight columns by the three-corner rule if some column has two pins and every column has at least one. Starting at the double pin, propagate in both directions. A failed pair has either two unpinned sites in some column or an unpinned site in each column. The sum of the resulting witness bounds is $8q^2+2^8q^8$. The pairs use disjoint sites, so expanding the product of these bounds counts all joint witnesses with an upper bound on each. This requires no independence.

Once one pair fills, a pin in the strip on each row suffices to fill the strip. A pin in each remaining column then fills the entire rectangle. The respective failure probabilities are bounded by $a q^8$ and $(w-8)q^a$. This gives $E(a,w)$. From the central rectangles it suffices to have one pin on each outer layer $h\ge7$ to force all sites outside the triangles to zero. Failure costs at most $4\sum_{h\ge7}q^{h+1}$. With these sites forced to zero the four tests suffice, proving the lower bound.
\end{proof}

\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
 & & & Upper bound & Lower bound\\
$L$ & Median $m$ & $m/L^2$ & for $G_L(m-1)$ & for $G_L(m)$\\
\midrule
20 & 345  & 0.862500 & 0.498229 & 0.505230\\
25 & 538  & 0.860800 & 0.496322 & 0.501133\\
30 & 775  & 0.861111 & 0.499019 & 0.502376\\
40 & 1377 & 0.860625 & 0.499295 & 0.501178\\
50 & 2151 & 0.860400 & 0.499422 & 0.500623\\
100 & 8602 & 0.860200 & 0.499895 & 0.500181\\
\bottomrule
\end{tabular}
\end{center}
The last two columns are rounded outwards after taking the weaker bound over the two cases $t=1$ and $t\ne1$. Each row proves that the indicated count is the first with completion probability at least one half. The third column is rounded to six decimals.

\section{Discussion}

At fixed $k$ the limiting completion fraction retains randomness even on arbitrarily large sheets. The rule that gives priority to corner modes and the rule with uniform ties have the same limit in this regime. They diverge when the number of offers is comparable to the side length. In particular, when $k/L\to\infty$ and $k=o(L^2)$ both complete in $(1+o_{\Prob}(1))r$ steps, yet their probabilities of completing in exactly $r$ steps tend to one and zero, respectively.

The finite certificates above use uniform sampling without replacement and apply to $k=1$. For $k>1$ rank-based selection need not produce a uniform set of pinned facets. Obtaining comparably sharp finite bounds for these policies remains open here. For example, at $L=30$ the rank count alone requires $116/900$ of the facets, so the limiting calculation at a target density of $5\%$ cannot be used at that size. Other questions concern deformations beyond first order and the effect of numerical rank thresholds near exceptional parameters.

\paragraph{Reproducibility.}
All numerical bounds follow by substitution in the displayed formulas. The accompanying Python scripts provide independent checks. The script \texttt{finite\_sheets.py} uses rational arithmetic for Proposition~\ref{prop:finite} and the table. The script \texttt{check\_choi.py} checks the limiting bounds and exceptional polynomials, enumerates the parity masks through layer six at $t=1,2,3$, and constructs the original velocity and bar matrices in twelve small examples using NumPy. The last checks use floating-point singular values. Neither script is needed for the limiting arguments.

\section*{Acknowledgment and methodology}
The topic was suggested by Gary P.~T.~Choi's \emph{Applied and Computational Geometry} description in the 2025--26 undergraduate research project list of the Department of Mathematics at The Chinese University of Hong Kong (project 7). The specific sampling question comes from the published work of Li and Choi~\cite{lc,general}.

GPT-6.3 Astra was used to formulate the results, develop and check the proofs, search the literature, write and run the computational checks, and draft the manuscript. The proofs have not been formally verified.


\begin{thebibliography}{9}
\bibitem{cm} S.~Chen and L.~Mahadevan.
\href{https://doi.org/10.1073/pnas.1820505116}{Rigidity percolation and geometric information in floppy origami}.
\emph{Proc. Natl. Acad. Sci. USA} \textbf{116} (2019), 8119--8124.

\bibitem{boolean} N.~Fraiman, L.~Lichev and D.~Mitsche.
\href{https://doi.org/10.1137/21M1449245}{On the power of choice for Boolean functions}.
\emph{SIAM J. Discrete Math.} \textbf{36} (2022), 1943--1954. \arx{2109.13079}.

\bibitem{bootstrap} I.~Hartarsky and A.~Teixeira.
Bootstrap percolation is local. \arx{2404.07903} (2024).

\bibitem{lc} R.~Li and G.~P.~T.~Choi.
\href{https://doi.org/10.1098/rspa.2024.0826}{Explosive rigidity percolation in origami}.
\emph{Proc. R. Soc. A} \textbf{481} (2025), 20240826.

\bibitem{general} R.~Li and G.~P.~T.~Choi.
\href{https://doi.org/10.1038/s42005-026-02640-5}{Rigidity control of general origami structures}.
\emph{Commun. Phys.} \textbf{9} (2026), article 217.

\bibitem{mcinerney} J.~McInerney, G.~H.~Paulino and D.~Z.~Rocklin.
\href{https://doi.org/10.1073/pnas.2202777119}{Discrete symmetries control geometric mechanics in parallelogram-based origami}.
\emph{Proc. Natl. Acad. Sci. USA} \textbf{119} (2022), e2202777119.
\end{thebibliography}
\end{document}